\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Sharp orbit distances in Lp[0,1] and the stable Fra\"iss\'e property}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Emb}{\operatorname{Emb}}
\title{Sharp orbit distances in $L_p[0,1]$\\ and the stable Fra\"iss\'e property}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The stable Fra\"iss\'e property asks whether two near-isometric
embeddings of the same finite-dimensional subspace can be made close
by a surjective linear isometry of the ambient space, with a distortion
threshold independent of the dimension. Among real or complex
$L_p[0,1]$, $1\le p<\infty$, only $L_2$ has this property, answering
Problem~4.13 of Cabello S\'anchez, Ferenczi and Randrianantoanina.
For $p\ne2$ and $d>1$, if both embeddings change each norm by a factor in $[d^{-1},d]$,
the supremum of their orbit distance in operator norm is $2^{1/p}d$.
With one embedding fixed to be the inclusion, it is $(1+d^p)^{1/p}$.
In the latter setting, every $r<2^{1/p}$ can be exceeded in every
sufficiently large dimension $n$ with $d-1$ exponentially small in $n$.
The construction uses two families of sparse sign vectors that
induce nearly identical norms, with small support intersections
for every pair of vectors drawn from different families.
\end{abstract}

\section{The orbit distance}

For $1\le p<\infty$ with $p\notin\{4,6,8,\ldots\}$, the ordinary
Fra\"iss\'e property of $L_p[0,1]$ gives a distortion threshold for
each target error and each dimension \cite[Example~2.4 and Theorem~4.1]{FLMT}.
Below that threshold an ambient isometry brings two embeddings of
the same subspace within the target error. Cabello S\'anchez, Ferenczi
and Randrianantoanina asked whether a single threshold works in every
dimension \cite[Problem~4.13]{CFR}.

Fix $\F=\R$ or $\mathbb C$ and let $X=L_p([0,1],\lambda;\F)$ with
Lebesgue measure and $1\le p<\infty$. Let $G$ be the group of
surjective $\F$-linear isometries of $X$. For a finite-dimensional
subspace $E\subset X$, let $i_E$ be the inclusion and let
$\Emb_d(E,X)$ consist of the $\F$-linear maps $T:E\to X$ such that
\[
 d^{-1}\norm{x}_p\le\norm{Tx}_p\le d\norm{x}_p
 \qquad(x\in E),\qquad d\ge1.
\]
Write $\norm{\cdot}$ for the operator norm. Since $G$ acts by
isometries, the distance between the orbits of two linear maps
$T,U:E\to X$ is
\[
 \Delta(T,U)=\inf_{g\in G}\norm{gT-U}.
\]
To measure the error uniformly over all finite-dimensional domains, we
take the supremum of the orbit distance. We also take the supremum
with the second embedding fixed to the inclusion. These give
\[
 D_p(d)=\sup_{E,T,U}\Delta(T,U),\qquad
 I_p(d)=\sup_{E,T}\Delta(T,i_E),
\]
where $T,U\in\Emb_d(E,X)$ and $E$ runs over all such subspaces.

The space $X$ is stable Fra\"iss\'e if for every $\varepsilon>0$
there exists $\delta>0$ such that for every $E$ and every
$T,U\in\Emb_{1+\delta}(E,X)$ there is $g\in G$ satisfying
$\norm{gT-U}\le\varepsilon$ \cite[pp.~440, 442]{CFR}.
Equivalently, $D_p(d)\to0$ as $d\downarrow1$.
Indeed, to pass from the infimum to an actual $g$, use the bound
$D_p(d)<\varepsilon$.

\begin{theorem}\label{thm:main}
Over either field, for $p\ne2$ and $d>1$ one has
\begin{equation}\label{eq:sharp}
 D_p(d)=2^{1/p}d,\qquad I_p(d)=(1+d^p)^{1/p}.
\end{equation}
These formulas hold also at $d=1$ for even integers $p\ge4$.
If $p$ is not an even integer, $D_p(1)=I_p(1)=0$.
For every $d\ge1$,
\[
 D_2(d)=d-d^{-1},\qquad I_2(d)=d-1.
\]
\end{theorem}

\begin{theorem}\label{thm:rate}
Let $p\ne2$ and $r<2^{1/p}$. There exists $c>0$ such that for
every sufficiently large $n$ there are an $n$-dimensional subspace
$E\subset X$ and $T\in\Emb_{1+\exp(-cn)}(E,X)$ with
$\Delta(T,i_E)>r$. If $p$ is not an even integer, these maps satisfy
\[
 \inf_{J\in\Emb_1(E,X)}\norm{T-J}>r .
\]
\end{theorem}

For $p\ne2$, the limit of $I_p(d)$ as $d\downarrow1$ is already
positive, so comparison with the inclusion suffices to disprove
stability. The Hilbert case is positive, as was known
\cite[Theorem~4.12(a) and p.~442]{CFR}. The restatement in
\cite[Problem~5.25]{CFR} singles out the exponents $p\ne2$ from the
original question.
Lusky had already shown that for even integers $p\ge4$, some
pairs of exact embeddings cannot be brought arbitrarily close by
an ambient isometry \cite[p.~6]{FLMT}. Theorem~\ref{thm:main} gives
the sharp distance in that exact case as well.

For non-even $p$, both suprema jump at $d=1$. The endpoint value zero
in Theorem~\ref{thm:main} follows from the ordinary Fra\"iss\'e theorem
of Ferenczi, L\'opez-Abad, Mbombo and Todorcevic
\cite[Theorem~4.1]{FLMT}, applied with arbitrarily small tolerance to
exact embeddings of a fixed $E$. In particular, for these $p$ and each
$E$, the orbit of $i_E$ is dense in $\Emb_1(E,X)$. Consequently
\begin{equation}\label{eq:exact}
 \Delta(T,i_E)=\inf_{g\in G}\norm{T-g^{-1}i_E}
              =\inf_{J\in\Emb_1(E,X)}\norm{T-J}.
\end{equation}
This explains the last assertion of Theorem~\ref{thm:rate}.

There is a dimension-independent stability theorem for the special
domains $\ell_p^n$ \cite[Proposition~3.7 and Theorem~3.8]{FLMT}.
In a different direction, Godefroy, Kalton and Li
\cite[Theorem~V.1]{GKL} constructed a fixed infinite-dimensional
subspace of real $L_1$ with embeddings of arbitrarily small distortion
at distance at least $1/2$ from every isometric embedding into $L_1$.
A restriction argument would require a single finite-dimensional
restriction that works simultaneously against all comparison maps.
We construct the finite-dimensional domains directly.

For the upper bound we move one image by an ambient isometry.
After discarding small tails, the two images are disjointly supported.
For the lower bound,
we approximate the same $p$th moment on $\F^n$ by two weighted sums
of $|f|^p$ for sparse linear forms $f$, with small support intersections
between forms from different sums. Assigning each form its own
interval realizes the sums as $p$th powers of $L_p$ norms. For
$p\ne2$, an ambient isometry preserves disjointness of the interval
indicators, so almost every point still carries a scalar multiple of
a single form. Summing the error over the coordinates belonging to
only one of the two forms at that point yields a bound that holds
for every ambient isometry.

\section{Upper bounds and the Hilbert case}

For any two linear maps $T,U:E\to X$ with $E$ finite-dimensional,
\begin{equation}\label{eq:upper}
 \Delta(T,U)\le\big(\norm{T}^p+\norm{U}^p\big)^{1/p}.
\end{equation}
To see this, fix $\epsilon>0$. Choose $0<t<1/2$ so that, uniformly
for $\norm{x}_p\le1$,
\[
 \norm{\mathbf 1_{[1-t,1]}Tx}_p\le\epsilon,\qquad
 \norm{\mathbf 1_{[0,t]}Ux}_p\le\epsilon .
\]
The bounds follow from absolute continuity of the integrals and finite
$\epsilon/2$-nets in the two compact images of the unit ball, since
restriction is contractive. Let $\phi$ be the increasing piecewise
affine bijection of $[0,1]$ with nodes $(0,0),(t,1-t),(1,1)$.
Then $gf=(\phi')^{1/p}(f\circ\phi)$ is an onto isometry by change of
variables, with inverse given by the same rule for $\phi^{-1}$.
After discarding the two small pieces, the images under $gT$ and $U$
are supported on opposite sides of $t$. Their difference therefore
has norm at most $(\norm{T}^p+\norm{U}^p)^{1/p}$ on the unit ball.
The discarded terms cost at most $2\epsilon$. Letting $\epsilon$ tend
to zero proves \eqref{eq:upper} and both upper bounds in \eqref{eq:sharp}.

For $p=2$ take $T,U\in\Emb_d(E,X)$. Write $T=VA$ and $U=WB$,
where $A=(T^*T)^{1/2}$ and $B=(U^*U)^{1/2}$. These operators are
invertible, so $V=TA^{-1}$ and $W=UB^{-1}$ are well-defined
isometric embeddings. The isometry
$Vx\mapsto Wx$ extends to $g\in G$ by completing orthonormal bases.
Both $A$ and $B$ lie between $d^{-1}I$ and $dI$ in the self-adjoint
order. Thus $\norm{gT-U}=\norm{A-B}\le d-d^{-1}$, and if $U=i_E$
then $B=I$ gives $\norm{A-I}\le d-1$. On a line $E$ take $T=d i_E$
and $U=d^{-1}i_E$ or $U=i_E$. The reverse triangle inequality gives
the matching lower bounds for every $g$.

In particular, the parenthetical bound $\varepsilon=\delta$ in \cite[Theorem~4.12(a), p.~441]{CFR} describes the approximation
of one embedding by an exact isometry into $X$, as explained there.
Indeed, $I_2(1+\delta)=\delta$. For the two embeddings in the action
on p.~440, the line example gives the sharp value
$D_2(1+\delta)=1+\delta-(1+\delta)^{-1}>\delta$ for $\delta>0$.
Both bounds are independent of dimension.

\section{A lower bound from sparse supports}

\begin{lemma}\label{lem:disjoint}
If $p\ne2$, every linear isometry of $X$ into itself preserves
disjointness of supports up to null sets.
\end{lemma}
\begin{proof}
For scalars $u,v$ put $q=p/2$. When $q>1$,
\[
 \tfrac12\big(|u+v|^p+|u-v|^p\big)
 \ge (|u|^2+|v|^2)^q\ge |u|^p+|v|^p .
\]
The first inequality uses convexity and the parallelogram identity.
When $q<1$ both inequalities reverse. In either case the second is
strict if $uv\ne0$, and both are equalities if $uv=0$. Integration
shows that disjointness of $f,h$ is equivalent to
\[
 \norm{f+h}_p^p+\norm{f-h}_p^p=2\norm{f}_p^p+2\norm{h}_p^p .
\]
A linear isometry preserves this identity.
\end{proof}

Fix $1\le k\le n$. A row $z\in\{-1,0,1\}^n$ will have exactly $k$
nonzero coordinates. Given a finite family $A$ of such rows $z_i$ with
positive weights $w_i$ summing to one, partition $[0,1]$ into intervals
$J_i$ of lengths $w_i$, ignoring endpoints. For $a\in\F^n$ put
$z\cdot a=\sum_{j=1}^n z_j a_j$. We use $A$ also for the map
from $\F^n$ into $X$ given by
\[
 Aa=\sum_i (z_i\cdot a)\mathbf 1_{J_i},\qquad
 Q_A(a)=\norm{Aa}_p^p=\sum_i w_i|z_i\cdot a|^p.
\]
For two such families $A,B$ assume, for some $0<\eta<1$, that
\begin{equation}\label{eq:overlap}
 |\supp z\cap\supp y|<\eta k
 \qquad\text{for every row $z$ of $A$ and every row $y$ of $B$.}
\end{equation}

\begin{lemma}\label{lem:separate}
Suppose $p\ne2$, \eqref{eq:overlap} holds and $B$ is injective.
On $E=B\F^n$ define $T(Ba)=sAa$, $U(Ba)=hBa$ with $s,h>0$. Then
\[
 \Delta(T,U)^p\ge (1-\eta)(s^p+h^p).
\]
\end{lemma}
\begin{proof}
Fix $g\in G$. By Lemma~\ref{lem:disjoint} the functions
$g\mathbf 1_{J_i}$ have pairwise disjoint supports. Put
$\alpha=\sum_i g\mathbf 1_{J_i}=g\mathbf 1_{[0,1]}$, so
$\int|\alpha|^p=1$. Almost everywhere, the vector with entries
$(gAe_j)(t)$, for the standard basis vectors $e_j$, is
$\alpha(t)z$ for a row $z$ of $A$. Where $\alpha(t)=0$, any row suffices. The vector with entries $(Be_j)(t)$
is a row $y$ of $B$. Counting just the coordinates belonging to one
support alone gives
\[
 \sum_{j=1}^n |s\alpha(t)z_j-hy_j|^p
 \ge (1-\eta)k\big(s^p|\alpha(t)|^p+h^p\big).
\]
Integrate this bound and compare the resulting sum with the
operator norm. The input norms satisfy $\sum_j\norm{Be_j}_p^p=k$,
since each row of $B$ has $k$ entries of modulus one and the
interval lengths sum to one. Thus
\[
 k\norm{gT-U}^p\ge\sum_j\norm{(gT-U)Be_j}_p^p
 \ge (1-\eta)k(s^p+h^p).
\]
This holds uniformly in $g$.
\end{proof}

\section{Two discretizations of the same moment}

Fix $0<\eta<1$ and set
\[
 \rho=4^{-1/\eta},\qquad k=\lfloor\rho n\rfloor,\qquad
 \beta=\rho\log 2 .
\]
We take $n$ large enough that $k\ge1$. Choose a random row $Z$
by taking a uniform $k$-element support and independent uniform
signs on it. Put $Q(a)=\E|Z\cdot a|^p$. On $\norm{a}_\infty=1$,
\begin{equation}\label{eq:moment}
 k/n\le Q(a)\le k^p .
\end{equation}
Indeed, a coordinate of modulus one belongs to the support with
probability $k/n$. Given that it belongs, averaging over its sign
gives at least one by convexity, since
$(|b+u|^p+|b-u|^p)/2\ge |u|^p$. The upper bound is immediate.

For a fixed $k$-element set $S$ and an independent uniform $k$-element
set $S'$, write $m=\lceil\eta k\rceil$. The chance that $S'$ contains
a prescribed $m$-element subset of $S$ is
$\prod_{j=0}^{m-1}(k-j)/(n-j)\le\rho^m$. Hence
\begin{equation}\label{eq:tail}
 \Pr\{|S\cap S'|\ge\eta k\}
 \le \binom{k}{m}\rho^m\le 2^k\rho^{\eta k}=2^{-k}.
\end{equation}

\begin{lemma}\label{lem:sample}
For all sufficiently large $n$ there exist two families $A,B$
satisfying \eqref{eq:overlap} and, for $C=A,B$,
\begin{equation}\label{eq:approx}
 (1-\tau)Q(a)\le Q_C(a)\le(1+\tau)Q(a)
 \quad(a\in\F^n),\qquad \tau=\exp(-\beta n/9).
\end{equation}
\end{lemma}

The approximation step uses the standard sampling and net method
for discretizing finite-dimensional $L_p$ norms, as in the proof of
\cite[Proposition~4]{Sch}. For the real $L_1$ case see also the
geometric formulation in terms of zonoids in \cite{BLM}.
We need a sample size large enough to approximate $Q$ on a fine net
and small enough that all pairs from opposite samples satisfy
\eqref{eq:overlap}. The exponential tail in \eqref{eq:tail} leaves
room for both requirements.

\begin{proof}
Draw two independent samples of $N=\lceil\exp(\beta n/3)\rceil$
independent copies of $Z$, assigning each occurrence weight $1/N$.
By \eqref{eq:tail} the chance that \eqref{eq:overlap} fails is
at most $N^2 2^{-k}$, which tends to zero since
$k\log 2\ge\beta n-\log 2$.

We record the concentration estimate we need. For independent copies
$Y_i$ of $Y\in[0,M]$, with $M>0$, and $u>0$,
\begin{equation}\label{eq:concentration}
 \Pr\left\{\left|N^{-1}\sum_iY_i-\E Y\right|\ge u\right\}
 \le 2\exp\big(-Nu^2/(2M^2)\big).
\end{equation}
Indeed, with an independent copy $Y'$ and any real $v$, Jensen's
inequality and symmetry give
\[
 \E e^{v(Y-\E Y)}\le\E e^{v(Y-Y')}
 =\E\cosh(v(Y-Y'))\le e^{v^2M^2/2}.
\]
The last inequality follows termwise from $(2j)!\ge 2^j j!$.
Multiply the bounds for the independent variables and apply Markov's
inequality with $v=u/M^2$ and $v=-u/M^2$ for the two tails.

On the unit ball for $\norm{\cdot}_\infty$, every function
$a\mapsto |z\cdot a|^p$ is $pk^p$-Lipschitz in that norm, since
$|z\cdot(a-b)|\le k\norm{a-b}_\infty$ and the derivative of
$t^p$ on $(0,k)$ is bounded by $pk^{p-1}$. Thus $Q$ and each $Q_C$
have the same Lipschitz bound. Take an $\ell_\infty$-net $\mathcal N$
of the unit sphere, with centers on the sphere and mesh
\[
 \gamma=\frac{\tau(k/n)}{4pk^p}.
\]
A maximal $\gamma$-separated set suffices. The disjoint open balls
of radius $\gamma/2$ about its points lie in the ball of radius
$1+\gamma/2$, so $|\mathcal N|\le(1+2/\gamma)^{2n}$ over either
field. Its logarithm is $O_{p,\eta}(n^2)$.

Apply \eqref{eq:concentration} at every net point with
$Y=|Z\cdot a|^p$, $M=k^p$ and $u=\tau k/(2n)$. For the two samples
together the probability of any failure is at most
\[
 4|\mathcal N|\exp\left(-\frac{N\tau^2(k/n)^2}{8k^{2p}}\right).
\]
This tends to zero because $N\tau^2\ge\exp(\beta n/9)$ and
$k/n\to\rho>0$. Off the net, on the sphere, the error is at most
$u+2pk^p\gamma=\tau k/n\le\tau Q(a)$ by \eqref{eq:moment}.
Homogeneity extends the estimate to all $a$. Both desired events
therefore hold together with positive probability.
\end{proof}

\begin{lemma}\label{lem:even}
If $p$ is an even integer, then for all sufficiently large $n$ one
can achieve \eqref{eq:overlap} with $Q_A=Q_B=Q$.
\end{lemma}
\begin{proof}
For even $p$, the norm moment is a polynomial in the entries of
the row, so finitely many monomial averages determine it. For each
row $z$ form the vector in $\R^{n^p}$ with entries
$z_{j_1}\cdots z_{j_p}$ indexed by ordered $p$-tuples. Its mean is
a convex combination of at most $n^p+1$ such vectors by
Carath\'eodory's theorem. Indeed, if
there are more positive weights, an affine dependence gives real
coefficients summing to zero, with zero vector sum when used as
coefficients of the vectors. Subtract a positive multiple of this
nonzero dependence from the weights until a first weight vanishes.
Iteration proves the assertion.

Use the resulting rows and weights for $A$. For $p=2\ell$ the expansion
of $(z\cdot a)^\ell(z\cdot\overline a)^\ell$ shows that $Q_A=Q$ over both
fields. Apply a single uniform random permutation of the $n$
coordinates to every row of $A$, retaining the weights, to obtain
$B$. Permutation invariance gives $Q_B=Q$. For each pair of indices,
the support of the first row in $A$ is fixed and that of the second
row in $B$ is uniform. By \eqref{eq:tail} the probability that any
pair violates \eqref{eq:overlap} is at most $(n^p+1)^2 2^{-k}$,
which tends to zero.
\end{proof}

\section{The sharp lower bounds}

Assume $p\ne2$. Choose the families above with $0\le\tau\le1/2$,
using $\tau=0$ in the exact case. Both maps are injective by
\eqref{eq:moment} and \eqref{eq:approx}. Put
\[
 b=\left(\frac{1-\tau}{1+\tau}\right)^{1/p},\qquad
 E=B\F^n,\qquad T(Ba)=dbAa,\qquad U(Ba)=hBa,
\]
where $h=1$ or $d$. By \eqref{eq:approx},
$b\norm{Ba}_p\le\norm{Aa}_p\le b^{-1}\norm{Ba}_p$.
Thus $T$ has lower and upper bounds $db^2$ and $d$.
Whenever $d\ge1+4\tau$ we have
\[
 b^{-1}\le\frac{1+\tau}{1-\tau}\le1+4\tau\le d,
 \qquad db^2\ge d^{-1}.
\]
Hence $T,U\in\Emb_d(E,X)$, and Lemma~\ref{lem:separate} gives
\begin{equation}\label{eq:lower}
 \Delta(T,U)^p\ge (1-\eta)(d^p b^p+h^p).
\end{equation}

For fixed $d>1$, Lemma~\ref{lem:sample} allows $n\to\infty$ with
$b\to1$ and $d\ge1+4\tau$ eventually. Taking $h=d$ and $h=1$
in turn and letting $\eta\downarrow0$ gives both lower bounds in
\eqref{eq:sharp}. For even $p\ge4$ the same argument at $d=1$
uses Lemma~\ref{lem:even} with $b=1$. Together with the preceding
upper bounds and the known exact case for non-even $p$, this proves
Theorem~\ref{thm:main}.

Finally, given $r<2^{1/p}$ choose $\eta$ so that
$(2(1-\eta))^{1/p}>r$. With the resulting $\beta$ take
$c=\beta/10$ and $d=1+\exp(-cn)$. Then
$\exp(-cn)/\tau=\exp(\beta n/90)\to\infty$ in
Lemma~\ref{lem:sample}. For all sufficiently large $n$ the construction
applies and the $p$th root of the right side of \eqref{eq:lower}
with $h=1$ exceeds $r$. Since $\dim E=n$, this proves
Theorem~\ref{thm:rate}, using \eqref{eq:exact} for its last assertion.

\appendix
\section{A fourth-moment proof for real \texorpdfstring{$L_1$}{L1}}\label{sec:lean}

The Lean formalization uses two averages over sign vectors, one
over the whole sign cube and one over a sampled list. The fourth
moment gives a lower bound on the full average, so a small absolute
sampling error is also small relative to that average. It also
shows that at least half of the cube stays far from every line
through a sampled vertex.

\begin{theorem}
Let \(X=L_1([0,1],\mathbb R)\) with Lebesgue measure. For each \(\delta>0\)
there are a finite-dimensional subspace \(E\subset X\) and linear maps
\(T,U:E\to X\) such that
\[
 (1+\delta)^{-1}\|z\|_1\le \|Sz\|_1\le (1+\delta)\|z\|_1
 \qquad(z\in E,\ S\in\{T,U\}),
\]
yet \(\|g\circ T-U\|\ge 1/4\) for every surjective linear isometry
\(g:X\to X\). Thus \(\varepsilon=1/8\) witnesses failure of the stable Fra\"iss\'e property.
\end{theorem}

\begin{proof}
Fix an integer \(q>16(1+\delta)/\delta\) and put \(n=96q^2\),
\(N=q^2n\), so \(96N=n^2\). All expectations below are uniform averages
over finite sets. For \(b\in C=\{-1,1\}^n\) and \(x\in\mathbb R^n\) put
\(f_b(x)=|b\cdot x|\) and \(M(x)=\mathbb E_b f_b(x)\).

\smallskip\noindent
\emph{Moments.}
In the expansion of a power of \(b\cdot x\), flipping one sign cancels
every monomial in which that sign has odd exponent. Hence
\[
 \mathbb E_b (b\cdot x)^2=\|x\|_2^2,\qquad
 \mathbb E_b (b\cdot x)^4=\sum_j x_j^4+6\sum_{j<k}x_j^2x_k^2
 \le 3\|x\|_2^4.
\]
For \(u\ge0\) we have
\(u^4+4u-4u^2=(u^2-2u)^2+4u(u-1)^2\ge0\).
Applying this to \(u=f_b(x)\) for unit \(x\) gives \(4M(x)\ge4-3=1\).
By homogeneity, \(M(x)\ge\|x\|_2/4\) everywhere.

\smallskip\noindent
\emph{Contraction.}
For any fixed list \(s=(s_1,\ldots,s_N)\in C^N\) and any choice
of vectors \(y_\sigma\) in the Euclidean unit ball indexed by
\(\sigma\in\{-1,1\}^N\), we claim
\[
 \left|\mathbb E_\sigma\sum_i\sigma_i f_{s_i}(y_\sigma)\right|
 \le B,\qquad B=\sqrt{Nn}.
\]
For the upper bound, remove the absolute values in the functions one
coordinate at a time. Pair sign sequences differing only at \(i\), with
chosen vectors \(x,y\) on the positive and negative sides respectively.
Writing \(u=s_i\cdot x\), \(v=s_i\cdot y\), their joint contribution at
\(i\) is \(|u|-|v|\le\max\{u-v,v-u\}\). After removing the absolute
value, keep or exchange the two vectors to attain this maximum. All other
coordinates contribute the same total for the pair. Repeating and applying Cauchy--Schwarz gives an
upper bound of
\[
 \mathbb E_\sigma\Big\|\sum_i\sigma_i s_i\Big\|_2
 \le\Big(\mathbb E_\sigma\Big\|\sum_i\sigma_i s_i\Big\|_2^2\Big)^{1/2}
 =\sqrt{Nn}.
\]
Applying the upper bound to \(y_{-\sigma}\) gives the lower bound.

\smallskip\noindent
\emph{Symmetrization and sampling.}
Set \(D_s(x)=\sum_i f_{s_i}(x)-NM(x)\). For every choice of unit-ball
vectors \(x_s\), take independent uniform lists \(s,t\in C^N\). For a sign
sequence \(\sigma\), let \(s^\sigma\) be the first list after exchanging
\(s_i,t_i\) wherever \(\sigma_i=-1\). This exchange preserves the joint law,
so averaging over independent signs gives
\begin{align*}
 \mathbb E_s D_s(x_s)
 &=\mathbb E_{s,t}\sum_i\big(f_{s_i}(x_s)-f_{t_i}(x_s)\big)\\
 &=\mathbb E_{s,t}\mathbb E_\sigma\sum_i\sigma_i
   \big(f_{s_i}(x_{s^\sigma})-f_{t_i}(x_{s^\sigma})\big).
\end{align*}
For fixed \(s,t\), contraction bounds the absolute value of the inner
average by \(2B\). Consequently some list \(s\) satisfies
\(|D_s(x)|\le4B\) on the whole ball. Otherwise, since \(D_s(0)=0\), we
could choose \(x_s,y_s\) there with \(D_s(x_s)-D_s(y_s)>4B\) for every
list, contradicting the average bounds for the two choices. Fix a list satisfying the uniform bound. For unit
\(x\), the error after division by \(N\) is at most
\(4/q\le\delta M(x)/(1+\delta)\). Scaling gives
\[
 (1+\delta)^{-1} M(x)\le N^{-1}\sum_i f_{s_i}(x)
 \le(1+\delta)M(x)\qquad(x\in\mathbb R^n).
\]

\smallskip\noindent
\emph{Hamming separation.}
Let \(C_0\) consist of the vertices \(b\in C\) satisfying
\(|s_i\cdot b|\le n/2\) for all \(i\). The union bound and the fourth moment give
\[
 \frac{|C\setminus C_0|}{|C|}
 \le\sum_i\frac{\mathbb E_b(s_i\cdot b)^4}{(n/2)^4}
 \le\frac{48N}{n^2}=\frac12.
\]
For \(b\in C_0\) the Hamming distance \(d\) from any \(s_i\) lies between
\(n/4\) and \(3n/4\), since \(s_i\cdot b=n-2d\). Thus for all real \(a,t\),
\[
 \sum_k|a s_{ik}-t b_k|=(n-d)|a-t|+d|a+t|
 \ge \tfrac n4(|a-t|+|a+t|)\ge\tfrac n2|t|.
\]

\smallskip\noindent
\emph{The isometry orbit.}
Use two partitions of \((0,1]\) into equal intervals, one indexed by
\(C\) with indicators \(h_b\), the other by \(1,\ldots,N\) with indicators
\(p_i\). Set
\[
 Jx=\sum_b(b\cdot x)h_b,\quad E=J(\mathbb R^n),\quad
 U(Jx)=Jx,\quad T(Jx)=\sum_i(s_i\cdot x)p_i.
\]
Since \(\|Jx\|_1=M(x)\), the map \(J\) is injective, and \(\|T(Jx)\|_1=N^{-1}\sum_i f_{s_i}(x)\) gives
the required inequalities. By Lemma~\ref{lem:disjoint}, the functions
\(g p_i\) have pairwise disjoint supports up to null sets. Thus almost
everywhere on the interval indexed by \(b\), the vector
\(((g\circ T-U)(Je_k))_{k=1}^n\) takes the value \(a s_i-b\) for some
\(i\) and real \(a\), allowing \(a=0\). Integrating the separation bound
with \(t=1\) over the intervals indexed by \(C_0\) gives
\[
 \sum_k\|(g\circ T-U)(Je_k)\|_1\ge\frac n2\frac{|C_0|}{|C|}\ge\frac n4.
\]
Each \(Je_k\) has norm one, so one of these terms gives the asserted
operator norm bound.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project treats the real $L_1[0,1]$
counterexample by the alternative argument in the appendix.
For every $\delta>0$, \texttt{Stable.counterexample\_L1} gives a
finite-dimensional subspace and two embeddings with norm bounds
$[(1+\delta)^{-1},1+\delta]$ for which the operator norm error
exceeds $\varepsilon=1/8$ for every surjective linear isometry.
The conclusion is \texttt{Stable.not\_stable\_L1}.
This suffices to refute the universal assertion in
\cite[Problem~4.13]{CFR}. The sharp constants, the exponential
estimate, the other exponents and the complex case are outside the
scope of the formalization.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}